\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Exact variable hierarchy for information and linear rank inequalities}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={An Exact Variable Hierarchy for Information and Linear Rank Inequalities},
  pdfkeywords={information inequalities, linear ranks, polymatroids, almost-entropic cone}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\usepackage{upquote}
\AddToHook{env/thebibliography/before}{\clearpage}
\newcommand{\Lin}{\mathcal L}
\newcommand{\Ent}{\mathcal E}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{An Exact Variable Hierarchy for Information\\ and Linear Rank Inequalities}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
For each $k\ge4$ we construct an integer polymatroid on $k$ labels that violates an unconditional integer information inequality by one. Yet any $k-1$ subsets of the labels, even overlapping ones, give a linear rank table over every field after taking unions and conditioning on any fixed subset. The representation may depend on the test. For the constructed tables we determine the minimum numbers of positive and negative coordinates of a separating homogeneous inequality, both in total and after restricting the count to subsets of sizes $2$ through $k-2$. One inequality attains the minima simultaneously for the almost-entropic cone and the closed linear rank cone over every field. For $k\ge16$ we can force at least $c\,2^k/(k^{3/2}\sqrt{\log_2 k})$ interior coordinates of each sign. We obtain extreme rays of each dual cone beyond the closed conic hull generated by pullbacks of valid inequalities on fewer variables and by valid inequalities below either interior count bound.
\end{abstract}



\section{How much can one fewer variable detect?}\label{sec:intro}

Consider a table of proposed joint entropies of $k$ variables. One test is to discard a variable and check whether the remaining table is entropic. A stronger test allows us to regroup variables into $k-1$ tuples, with repetitions and overlaps, and to condition on another tuple. Even if every such test gives exactly the ranks of subspaces over \emph{every} field, the original table can violate a valid information inequality. How many terms must such an inequality use?

For a suitable family of examples, every separating inequality needs exponentially many terms of each sign. To see why, consider a table that becomes linear when we increase just one entry. Any test that misses this entry must accept the table. At the same time, any inequality separating the table from linear ranks must give that entry a positive coefficient. Decreases force negative coefficients. We use many disjoint groups of entries to make these two arguments work together.

\subsection{Tables and substitutions}
A table $h$ on a finite set $E$ has one real coordinate $h(U)$ per nonempty $U\subseteq E$. Set $h(\varnothing)=0$. It is a polymatroid if it is nondecreasing under inclusion and
\[
             h(P)+h(Q)\ge h(P\cup Q)+h(P\cap Q)
                \qquad(P,Q\subseteq E).
\]
A $K$-linear table has $h(U)=\dim_K\sum_{i\in U} V_i$ for subspaces $V_i$ of a finite-dimensional space. An entropic table records joint entropies in bits of finite-valued random variables. Denote the closed conic hulls of these two classes by $\Lin_K(E)$ and $\Ent(E)$, respectively. The second is the almost-entropic cone. We use the closed conic formulation throughout. For an integer rank table represented over $\mathbb F_2$, a basis of each $V_i$ applied as linear forms to the same vector of independent fair bits realizes the table exactly as entropies.

Write $[a]=\{1,\ldots,a\}$. Given $T,S_1,\ldots,S_a\subseteq E$, define a \emph{conditioned union table} on $[a]$ by
\begin{equation}\label{eq:union}
 h_{T,S}(J)=h\left(T\cup\bigcup_{j\in J}S_j\right)-h(T)
                         \qquad (J\subseteq[a]).
\end{equation}
The $S_j$ may be empty, repeat, overlap or meet $T$. We count the $a$ input sets, with $T$ free. For a linear representation take the quotient by $\sum_{i\in T}V_i$ and use the images of the sums for the $S_j$. For a finite law, \eqref{eq:union} is the average of the entropy tables of the tuples under the conditional laws given the tuple on $T$. Consequently both closed cones are preserved. The conditioning in \eqref{eq:union} imposes no hypothesis of independence or functional dependence.

Write a homogeneous inequality in the direction
\[
       \Phi(h)=\sum_{\varnothing\ne U\subseteq E} c_U h(U)\ge0
\]
and collect equal coordinates before counting signs. A separator of $h$ for a cone is a real form nonnegative on the cone with $\Phi(h)<0$. For $|E|=k$, put
\[
 p(\Phi)=\#\{U:2\le|U|\le k-2,\ c_U>0\},\qquad
 n(\Phi)=\#\{U:2\le|U|\le k-2,\ c_U<0\}.
\]
Call the coordinates of sizes $2$ through $k-2$ \emph{interior}. The total counts use all nonempty sets. Equal nonzero coefficient values at different sets count separately.

\subsection{Results}
\begin{theorem}[Exact variable threshold and both signs]\label{thm:main}
For each $k\ge4$ there is an integer polymatroid $h$ on exactly $k$ labels with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $a<k$ and every choice in \eqref{eq:union}, $h_{T,S}$ is linear over every field. In particular, it is entropic in bits.
\item A single homogeneous integer form $\Phi_0$ is valid on $\Ent(E)$ and every $\Lin_K(E)$ and has $\Phi_0(h)=-1$.
\item For $k\ge16$ the table can be chosen so that every separator $\Phi$ for any of these cones satisfies
\begin{equation}\label{eq:signed}
              \min\{p(\Phi),n(\Phi)\}
              \ \ge\ c\,\frac{2^k}{k^{3/2}\sqrt{\log_2 k}},
\end{equation}
where one may take $c=1/2048$. The singleton ranks sum to $O(k2^k)$.
\end{enumerate}
\end{theorem}

We give the exact counts for these examples in Theorem~\ref{thm:exact}. If the defining list has length $m$, the minimum total number of coordinates of each sign is $2m+1$. A single integer separator attains both minima as well as the interior minima. The exponential rate in \eqref{eq:signed} is best possible since there are only $2^k-1$ coordinates. The estimate does not determine the best polynomial factor as a function of $k$.

In (i) all unions in one test have a common representation. Different tests can use different representations. A single representation on $E$ working for all tests would represent the original table, contradicting (ii).

\begin{corollary}[Extreme rays]\label{cor:main}
For each of the cones on $k\ge4$ labels there is an extreme ray of its dual outside the closed conic hull of all valid forms obtained from fewer variables by \eqref{eq:union}. For $k\ge16$ this remains true if one also includes all valid $k$-variable forms failing \eqref{eq:signed} among the generators.
\end{corollary}
Here the forms on fewer variables are valid for the corresponding cone on those variables, and the substitution acts by composition with \eqref{eq:union}. The claim concerns these operations and closed conic generation. A proof using auxiliary variables with new joint extension constraints is outside its scope.

\subsection{Relation to earlier work}
Zhang and Yeung \cite{zhangyeung} proved a non-Shannon information inequality on four variables. E.~P. Csirmaz and L. Csirmaz \cite{csir} give two infinite families of five-variable inequalities. Our question about an inequality on $k$ variables is whether a single table violating it can pass \emph{every} conditioned union test on fewer variables.

For linear ranks, Kinser \cite[Theorem~1]{kin} and Dougherty, Freiling and Zeger \cite[Theorem~7]{dfz46} established the need for increasing numbers of variables. The latter argument uses representable alternatives differing in one coordinate, with points chosen in general position over a sufficiently large field. Here the smaller tests have exact representations even over the two-element field, and the full obstruction is witnessed by an unconditional entropy inequality. The sign bounds apply to every separator, including those valid only for a particular field.

The positive-term threshold of \cite{five} asks how few positive terms a non-Shannon inequality can have. The examples of \cite{depth} force positive support exponential in the number of elements of an ordinary matroid. We count labels of integer polymatroids. A substitution uses whole labels throughout. We use the propagation inequality of \cite[Lemma~3.1]{depth} and adapt its changes at the receiving ends of links. To obtain matching counts for both signs we also change participant ranks, and we choose the endpoint changes so that even a conditioned test requires all $k$ inputs.

Section~\ref{sec:four} illustrates both issues on four labels. Section~\ref{sec:path} proves the inequality used in the construction. Sections~\ref{sec:tables} and~\ref{sec:realize} establish the exact counts. Section~\ref{sec:lists} makes the list long while forcing all $k$ generators. Section~\ref{sec:dual} proves the extreme-ray assertion.

\section{A four-label example}\label{sec:four}
We use $H(U)$ for $h(U)$ and juxtaposition for union. Write
\[
 I(P;Q\mid R)=H(PR)+H(QR)-H(PQR)-H(R),\qquad
 I(P;Q)=I(P;Q\mid\varnothing).
\]
Consider the table on $A,B,x,y$ below. The columns record which of $A,B$ are present in addition to $U$.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
$U$ & $H(U)$ & $H(AU)$ & $H(BU)$ & $H(ABU)$\\
\midrule
$\varnothing$ & 0 & 9 & 5 & 13\\
$x$ & 11 & 19 & 15 & 23\\
$y$ & 12 & 21 & 15 & 23\\
$xy$ & 20 & 23 & 23 & 23\\
\bottomrule
\end{tabular}
\end{center}
The inequality we will use here is
\begin{equation}\label{eq:four}
\begin{aligned}
 I(A;B)\le {}& I(A;y)+I(B;x\mid y)\\
 &+2I(A;B\mid x)+I(B;x\mid A)+I(A;x\mid B).
\end{aligned}
\end{equation}
This is the Zhang--Yeung inequality \cite{zhangyeung,dfz43} in the variable order $(B,x,A,y)$, as is seen by using $I(A;B)-I(A;B\mid x)=I(B;x)-I(B;x\mid A)$. Its left side on the table is one. Every term on its right is zero. For example, the second term is $15+20-23-12=0$. Section~\ref{sec:path} proves validity of \eqref{eq:four} as the first case of a family.

For this same table the following ten single-entry changes give representations over every field. Each column is a separate alternative. We obtain them in Section~\ref{sec:realize} by taking $X_1=x$ and $X_2=y$.
\begin{center}
\begin{tabular}{lrrrrr@{\hspace{1.3em}}rrrrr}
\toprule
 & \multicolumn{5}{c}{Increase by one} & \multicolumn{5}{c}{Decrease by one}\\
\cmidrule(lr){2-6}\cmidrule(lr){7-11}
Entry & $AB$ & $Ax$ & $Bx$ & $By$ & $xy$ & $ABx$ & $Ay$ & $Bxy$ & $x$ & $B$\\
\midrule
Old & 13 & 19 & 15 & 15 & 20 & 23 & 21 & 23 & 11 & 5\\
New & 14 & 20 & 16 & 16 & 21 & 22 & 20 & 22 & 10 & 4\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Detecting a violation.}
Suppose the sets used in \eqref{eq:union} include $AB,Ay,By,ABx$. The first three have empty intersection, so $T=\varnothing$. To form $AB,Ay,By$, choose generators covering $B,A,y$, respectively, in those unions. They must be distinct, since no one generator could cover the two indicated labels and be contained in both corresponding unions. All three omit $x$. Forming $ABx$ needs a fourth generator. With only three inputs at least one of these changes is invisible, so the entire test agrees with one linear table.

\paragraph{Forcing signs.}
Normalize a separator by $\Phi(h)=-1$. Evaluating it on the ten alternatives forces $c_S\ge1$ in every column of the first group and $c_S\le-1$ in every column of the second. For instance, $0\le\Phi(h)-c_{Bxy}$ forces $c_{Bxy}\le-1$. This gives at least five coordinates of each sign. The following form attains both bounds.
\begin{equation}\label{eq:foursharp}
\begin{aligned}
 3\bigl(H(AB)+H(Ax)+H(Bx)\bigr)&+2\bigl(H(By)+H(xy)\bigr)-4H(ABx)\\
 &-2\bigl(H(Ay)+H(B)+H(x)+H(Bxy)\bigr)\ge0 .
\end{aligned}
\end{equation}
Its value is $3\cdot47+2\cdot35-4\cdot23-2\cdot60=-1$. It follows by adding $I(A;y)+I(B;x\mid y)$ to the right side of \eqref{eq:four}. These two terms vanish on the example. This simple adjustment is useful again in the general case.

\section{An inequality along a list}\label{sec:path}
We recall the propagation argument of \cite[Lemma~3.1]{depth}. It uses one conditional copy for entropy \cite[Lemma~2]{dfz43}. The linear version follows from the common-information tree inequalities of \cite[equation~(25) and Theorem~3]{dfz46}.

\begin{lemma}\label{lem:path}
Let $X_1,\ldots,X_m$, $m\ge2$, be tuples, put $C=X_1$ and choose $L_j\in\{A,B\}$ for $1\le j<m$. Let $n_A,n_B$ count the occurrences of the two labels among the $L_j$. Define
\[
 \alpha=I(A;B\mid C),\quad\beta=I(B;C\mid A),\quad\gamma=I(A;C\mid B).
\]
Even if tuples overlap, the following form is nonnegative on the almost-entropic cone and on every closed linear rank cone.
\begin{equation}\label{eq:path}
\begin{aligned}
 \Phi_0={}& I(A;X_m)-I(A;B)+\sum_{j=1}^{m-1} I(L_j;X_j\mid X_{j+1})\\
          &+2\alpha+(n_A+1)\beta+n_B\gamma .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
For a finite law take a copy $R$ of $C$ given $AB$, independent of the original variables conditional on $AB$. We bound $I(R;X_j)$ at the two ends and estimate its decrease along each link.

At the starting point $I(A;B)=I(A;R)+\alpha-\gamma$, by expanding $I(A;BR)$ in two orders. Also
\[
 I(A;R)-I(R;C)\le I(R;A\mid C)
 \le I(RB;A\mid C)
 \le \alpha+I(R;AC\mid B)=\alpha+\gamma.
\]
The last step uses $I(R;C\mid AB)=0$. Thus $I(A;B)\le I(R;C)+2\alpha$.
At a link write $X=X_j$, $Y=X_{j+1}$, $L=L_j$. The chain rule gives
\begin{align*}
 I(R;X)-I(R;Y)
 &\le I(R;X\mid Y)\le I(L;X\mid Y)+I(R;X\mid LY),\\
 I(R;X\mid LY)&\le I(R;XY\mid L)\le I(R;AB\mid L).
\end{align*}
The last inequality follows by adjoining $AB$ and using conditional independence. Its right side is $\beta$ for $L=A$ and $\gamma$ for $L=B$. At the endpoint,
\[
 I(R;X_m)\le I(A;X_m)+I(R;X_m\mid A)\le I(A;X_m)+\beta .
\]
Adding these estimates proves \eqref{eq:path} for entropy.

For linear ranks use the intersection $W$ of the spaces of $A,B$. We have $H(W)=I(A;B)$ and $H(W)-I(W;C)\le\alpha$, since the image of $W$ modulo the space of $C$ lies in the intersection of the images. At each link
\[
 I(W;X)-I(W;Y)\le I(W;X\mid Y)\le I(L;X\mid Y)
\]
because $W$ is contained in $L$. Finally $I(W;X_m)\le I(A;X_m)$. This proves the stronger linear inequality with just $\alpha$ as the correction. All three conditional informations are nonnegative on linear tables. The conclusions extend to closed conic hulls by linearity and continuity.
\end{proof}

For $m=2$, $X_1=x$, $X_2=y$ and $L_1=B$ we recover \eqref{eq:four}. For general $m$ the coefficients in \eqref{eq:path} are integers after expansion. Our aim is to make the initial information one while setting every term that bounds it to zero.

\section{One table and disjoint changes of both signs}\label{sec:tables}
Let $E=\{A,B\}\sqcup D$, where $D$ consists of $d=k-2$ participants. Consider a list of $m\ge2$ distinct nonempty subsets $X_j$ of $D$ forming an antichain. Its first and last members are $\{x\}$ and $\{y\}$. For $U\subseteq D$ record the indices hit by $U$ as $Z(U)=\{j:X_j\subseteq U\}$. We require
\begin{equation}\label{eq:clean}
                Z(X_j\cup X_{j+1})=\{j,j+1\}\qquad(1\le j<m).
\end{equation}
Write $L_{m-1}=B$ and alternate $B,A$ going backwards. Thus the links with any fixed label have disjoint endpoint pairs. We adapt the alternating labels and receiver changes of \cite{depth}, using ordinary subset containment to define the hits. We will also change ranks at the unions of consecutive members and in the participant table itself.

\subsection{The prescription}
For $L\in\{A,B\}$ define $r_L(U)$ by the table, with $Z=Z(U)$. Call $j+1$ a receiver for $L$ if $L_j=L$. In the last row, $\tau_L(U)$ is the least cardinality of a subset of $U$ that belongs to that row for $L$.
\begin{center}
\begin{tabular}{lc}
\toprule
Condition & $r_L(U)$\\
\midrule
$Z=\varnothing$ & $0$\\
$Z=\{m\}$ and $L=A$ & $0$\\
$Z$ consists of one receiver for $L$ & $2$\\
Any other single hit & $1$\\
$Z=\{j,j+1\}$ and $L_j=L$ & $2$\\
All other cases & $5+|U|-\tau_L(U)$\\
\bottomrule
\end{tabular}
\end{center}
The last row is upward closed. In that row $r_L$ increases strictly along strict inclusions, since $\tau_L$ can only decrease. At any minimal member of that row the value is just five, regardless of its size. This choice will keep the number of copies needed for each subset bounded.

Write $[P]$ for the indicator of a condition. Define
\begin{equation}\label{eq:uvw}
\begin{aligned}
 e&=[\{y\}\subsetneq U],\qquad u=r_A(U)+e,\qquad v=r_B(U),\\
 w&=1-[U=\{x\}]+[|Z|\ge2]+e .
\end{aligned}
\end{equation}
We intend $u,v,w$ to be $I(A;U),I(B;U),I(A;B\mid U)$, respectively. For common dimensions $a_0,b_0$ and a participant table $P$ with $P(\varnothing)=0$, prescribe
\begin{equation}\label{eq:rank}
\begin{aligned}
 H(U)&=P(U), & H(AU)&=a_0+P(U)-u,\\
 H(BU)&=b_0+P(U)-v, & H(ABU)&=a_0+b_0+P(U)-u-v-w .
\end{aligned}
\end{equation}
The choices of $P,a_0,b_0$ will be given in Section~\ref{sec:realize}. No polymatroid axiom is assumed at this stage.

Already $I(A;B)=w(\varnothing)=1$. At $X_1$ the triple is $(1,1,0)$, so $\alpha=\beta=\gamma=0$ by the chain rule. At $X_m$ we have $u=0$. On any link labelled $A$ the term $e$ vanishes both at the receiver and at the union, since only the last link involves $y$ and it uses $B$. Hence
\[
 I(L_j;X_j\mid X_{j+1})=
 r_{L_j}(X_j\cup X_{j+1})-r_{L_j}(X_{j+1})=2-2=0
\]
by \eqref{eq:clean}. Thus $\Phi_0(h)=-1$ for \emph{any} such common choices.

\subsection{Where the coefficients are forced}
Write $Y_i=X_i\cup X_{i+1}$. A change on a family $\mathcal C$ by one unit means adding or subtracting its coordinate indicator $\mathbf1_{\mathcal C}$ to or from $h$. Define
\begin{align}
 \mathcal P_i&=\{L_iU:Z(U)=\{i+1\}\},&
 \mathcal N_i&=\{L_iU:Z(U)=\{i,i+1\}\},\nonumber\\
 \mathcal Y_i&=\{U:Z(U)=\{i,i+1\}\},&
 \mathcal X_j&=\{U:Z(U)=\{j\}\},\label{eq:families}\\
 \mathcal B_0&=\{BU:Z(U)=\varnothing\}.&&\nonumber
\end{align}
Here $1\le i<m$, $2\le j<m$ and $U$ ranges over subsets of $D$. In particular there is no $\mathcal X_m$.

\begin{proposition}[Signed changes]\label{prop:alt}
There are integer choices in \eqref{eq:rank} with singleton sum $O(d2^d)$ for which every change in the table below, made \emph{separately}, gives a table linear over every field. A displayed set such as $AB$ stands for the one-coordinate family $\{AB\}$.
\begin{center}
\begin{tabular}{lclc}
\toprule
Increase by one & Number & Decrease by one & Number\\
\midrule
$\mathcal P_i$ & $m-1$ & $\mathcal N_i$ & $m-1$\\
$\mathcal Y_i$ & $m-1$ & $\mathcal X_j$ & $m-2$\\
$AB,Ax,Bx$ & $3$ & $ABx,Ay,x,\mathcal B_0$ & $4$\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

These $4m+2$ families are nonempty and pairwise disjoint. For the indexed families use $X_{i+1}$, $Y_i$ or $X_j$ as the participant part, and for $\mathcal B_0$ use the empty set. The special entries $Ax,Bx$ cannot be receivers, and $Ay$ cannot be one since the last link uses $B$. The number of labels from $\{A,B\}$, their identities and the hit set now distinguish all the families.

\begin{theorem}[Exact counts for the constructed table]\label{thm:exact}
For the table of Proposition~\ref{prop:alt}, any separator for any cone in Theorem~\ref{thm:main} has at least $2m+1$ positive and at least $2m+1$ negative coordinates in total. When $m\ge3$, its interior counts satisfy
\begin{equation}\label{eq:counts}
 p(\Phi)\ge 2m+1,\qquad n(\Phi)\ge m+1+\ell,\qquad
 \ell=\#\{j:2\le j<m,\ |X_j|\ge2\}.
\end{equation}
One integer form attains all four bounds simultaneously for all these cones. When $m=2$ the interior minima are $(5,1)$ for $k=4$ and $(5,2)$ for $k>4$.
\end{theorem}
\begin{proof}
Assume Proposition~\ref{prop:alt}. Scale any separator to $\Phi(h)=-1$. All the changed tables belong to every cone under consideration, using the binary representation for entropy. For each family $\mathcal C$ in the proposition this gives
\begin{equation}\label{eq:forced}
       \sum_{S\in\mathcal C} c_S\ge1\quad\text{for an increase},\qquad
       \sum_{S\in\mathcal C} c_S\le-1\quad\text{for a decrease}.
\end{equation}
Counting disjoint families gives the total bounds. If $m\ge3$, all positive families are interior, as are the $\mathcal N_i$, $ABx$, $Ay$ and the $\ell$ indicated $\mathcal X_j$. Indeed $D$ hits all $m$ positions, so one or two hits force a proper participant subset. For $m=2$ all five positive families are still interior. The entry $Ay$ is interior, as is $ABx$ if $k>4$.

For attainment, the endpoint terms in \eqref{eq:path} cancel their contributions at $A$, but the correction $(n_A+1)\beta$ still contributes $-(n_A+1)H(A)$. Put $\rho=n_A+1$ and use
\begin{equation}\label{eq:attain}
 \Psi=\Phi_0+\rho\bigl(I(A;y)+I(B;X_{m-1}\mid y)\bigr).
\end{equation}
Both added terms are nonnegative on the cones and vanish at $h$. Hence $\Psi(h)=-1$. The added expression cancels the remaining coefficient at $A$ without introducing a new coordinate. To see every coefficient, put $t_i=1+\rho[i=m-1]$. Expansion gives
\begin{equation}\label{eq:expanded}
\begin{aligned}
 \Psi={}&(m+1)H(AB)+(\rho+2)H(Ax)+(n_B+2)H(Bx)\\
 &-(m+2)H(ABx)-(\rho+1)H(Ay)-2H(x)-(n_B+1)H(B)\\
 &+\sum_{i=1}^{m-1} t_i\bigl(H(L_iX_{i+1})+H(Y_i)-H(L_iY_i)\bigr)
     -\sum_{j=2}^{m-1}H(X_j).
\end{aligned}
\end{equation}
Each term lies in its own family of Proposition~\ref{prop:alt}, with the prescribed sign. In particular the representative of $\mathcal B_0$ is $B$, and the representative of $\mathcal X_j$ is $X_j$. This proves attainment for $m\ge3$ and for $k=4$.

If $m=2$ and $k>4$, the list is $(x,y)$ with unused participants. In this case $v(D)=v(xy)=2$. Add $2I(B;D\setminus\{x,y\}\mid xy)$ to $\Psi$. This term vanishes on $h$ and replaces $2H(xy)-2H(Bxy)$ by $2H(D)-2H(BD)$. The total counts stay at five of each sign. Now $BD$ is a boundary coordinate and the only negative interior coordinates are $Ay$ and $ABx$.
\end{proof}

The exact minima concern this particular $h$. They do not optimize the lower bound over all $k$-label polymatroids. The distinction between total and interior counts matters for the singleton list, where $\ell=0$.

\section{Constructing the linear alternatives}\label{sec:realize}
We prove Proposition~\ref{prop:alt}. Each alternative has its own subspaces. We first specify the desired information triple $u',v',w'$ and then choose the dimensions and participant ranks so that \emph{only} the designated coordinates change.

\subsection{Four increasing functions}
Put $s=w'(\varnothing)$. In each case choose an indicator $f\le s$ so that
\begin{equation}\label{eq:channels}
             f,\qquad g_A=u'-f,\qquad g_B=v'-f,\qquad
             g_\Sigma=w'-s+f
\end{equation}
are nonnegative, integer, nondecreasing with $U$ and zero at the empty set. Their sum is $G=u'+v'+w'-s$. Write $F=u+v+w-1$ for comparison.

\paragraph{Changes associated with a link.}
Fix $1\le i<m$. Put $L=L_i$, let $L^*$ be the other label, and write $u_A=u$, $u_B=v$. Set
\[
 s=1,\qquad f=[Z\cap[i]\ne\varnothing],\qquad
 R_i=[Z=\{i+1\}],\qquad Q_i=[Z=\{i,i+1\}].
\]
Choose $(\delta,\epsilon)$ from the table and set
\begin{equation}\label{eq:link}
 u'_L=u_L-\delta,\qquad u'_{L^*}=u_{L^*}-\epsilon\delta,\qquad w'=w+\delta .
\end{equation}
Thus $G-F=-\epsilon\delta$. This will be the change in $P(U)$, leaving the rank at $L U$ changed by $(1-\epsilon)\delta$ and both $L^*U$ and $ABU$ fixed, by \eqref{eq:rank}.
\begin{center}
\begin{tabular}{lccc}
\toprule
Change & $\delta$ & $\epsilon$ & Range\\
\midrule
$+1$ on $\mathcal P_i$ & $R_i$ & $0$ & $1\le i<m$\\
$-1$ on $\mathcal N_i$ & $-Q_i$ & $0$ & $1\le i<m$\\
$+1$ on $\mathcal Y_i$ & $-Q_i$ & $1$ & $1\le i<m$\\
$-1$ on $\mathcal X_{i+1}$ & $R_i$ & $1$ & $1\le i<m-1$\\
\bottomrule
\end{tabular}
\end{center}

First take $\epsilon=0$. In either private function set aside the increasing summand $e$ when the label is $A$. At a single hit, the only zero of the original $r$ occurs for $A$ at the final position, where $f=0$. A receiver reduced by one still has value one. Entering the last row of the defining table raises the value before subtracting $f$ from at most three to at least five. Within that row strict growth absorbs any increase of $f$.

Consider a move from a single hit to $\{j,j+1\}$ for the private function of $L_j$. Before subtracting $f$, the source $j$ has value one by alternation. The pair has value at least two. Coming from the receiver $j+1$, $f$ can increase only for $i=j$. In that case $\delta=R_i$ lowers the receiver from two to one, while $\delta=-Q_i$ raises the pair from two to three. Both choices supply the needed unit. With a fixed hit set there is no decrease.

For $\epsilon=1$ only the private function of $L^*$ needs a further check. If $\delta=R_i$, the changed receiver is internal, so its original value for $L^*$ is one, $e=f=0$ there, and the new private value is zero. All predecessors outside this family have no hits. Including the final receiver here would fail, since $u(\{y\})=0$. If $\delta=-Q_i$, the extra unit at the pair lies in the last row for $L^*$. On leaving this pair for more hits, $f$ stays one and strict growth of $r_{L^*}$ pays for losing the extra unit.

For both choices of $\epsilon$,
\[
           g_\Sigma-e=[|Z|\ge2]-[U=\{x\}]+f+\delta .
\]
With no hits this is zero. With a single hit it is zero or one, and the exceptional subtraction at $\{x\}$ lowers the value there to zero. With at least two hits it is $1+f$ except at the changed pair for $\delta=-Q_i$, where it is one. Every larger hit set containing that pair has $f=1$. This proves the required monotonicity.

\paragraph{Changes at the ends.}
Use $\xi=[U=\{x\}]$, $\eta=[U=\{y\}]$, $J=[Z\ne\varnothing]$ and $N=[U\ne\varnothing]$. The table gives increments relative to the unprimed triple. Its last column will determine the participant padding.
\begin{center}
\begin{tabular}{lccrrrr}
\toprule
Change & $s$ & $f$ & $u'-u$ & $v'-v$ & $w'-w$ & $G-F$\\
\midrule
$+AB$ & 0 & 0 & 0 & 0 & $N-1$ & $N$\\
$-ABx$ & 1 & 0 & 0 & 0 & $\xi$ & $\xi$\\
$+Ax$ & 1 & 0 & $-\xi$ & 0 & $\xi$ & 0\\
$+Bx$ & 1 & 0 & 0 & $-\xi$ & $\xi$ & 0\\
$-x$ & 1 & 0 & $-\xi$ & $-\xi$ & $\xi$ & $-\xi$\\
$-Ay$ & 1 & $J$ & $\eta$ & 0 & $-\eta$ & 0\\
$-\mathcal B_0$ & 0 & 0 & 0 & $-J$ & $J-1$ & 0\\
\bottomrule
\end{tabular}
\end{center}
For $+AB$, $g_\Sigma$ is zero at $\varnothing,\{x\}$ and $1+[|Z|\ge2]+e$ elsewhere. In the next four rows $g_\Sigma=[|Z|\ge2]+e$. Lowering $u$ or $v$ at $\{x\}$ changes a value of one at a minimal nonempty set to zero. For $-Ay$,
\begin{align*}
 g_A&=r_A(U)+[y\in U]-J,\qquad g_B=r_B(U)-J,\\
 g_\Sigma&=J-\xi-\eta+[|Z|\ge2]+e .
\end{align*}
The private functions vanish before the first hit. At the first hit the terms preceding the subtraction are at least one and remain nondecreasing. In the last function the two exceptional singletons have value zero. For $-\mathcal B_0$, $g_B$ is the same as for $-Ay$ and $g_\Sigma=J-\xi+[|Z|\ge2]+e$ is again increasing. This checks \eqref{eq:channels} for all the alternatives.

\subsection{Subspaces for the prescribed information}
We give the linear sharing construction explicitly. For background on sharing by minimal authorized sets see \cite{beimel47}. For a nonnegative increasing integer function $g$ with $g(\varnothing)=0$, take the indicators of $g(U)\ge l$ for $1\le l\le g(D)$. One such indicator determines which participant sets should span a specified nonzero vector $z$ in a space of secrets.

For each inclusion-minimal set $W$ where the indicator is one, order its members. Give the first $|W|-1$ members distinct fresh basis vectors and the last member $z$ minus their sum. Use disjoint fresh directions for each $W$ and each level. In any combination belonging to the space of secrets the coefficients on the vectors of a group must all agree, by cancellation in its fresh directions. An incomplete group therefore contributes zero to this intersection. A complete group supplies $z$. This works for $|W|=1$ as well.

Use the following mutually independent summands for \eqref{eq:channels}.
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item When $s=1$, put the same line in $A$ and $B$, revealing its generator according to $f$. Keep this line even if $f$ vanishes identically. For $s=0$ omit the line. Its contribution to the triple is $(f,f,s-f)$.
\item For each level of $g_A$ use a separate line in $A$ alone, and for each level of $g_B$ a line in $B$ alone. These give $(g_A,g_B,0)$ in total.
\item For each level of $g_\Sigma$ take independent lines in $A$ and $B$ and reveal the sum of their generators. Knowledge of the sum makes the two lines coincide modulo the participant span, without revealing either individually. The contribution is $(0,0,g_\Sigma)$.
\end{enumerate}
The contributions sum to $(u',v',w')$ over every field. The raw dimensions of $A,B$ are $s+g_A(D)+g_\Sigma(D)=u'(D)+w'(D)$ and $v'(D)+w'(D)$. Set
\[
       a_0=u(D)+w(D),\qquad b_0=v(D)+w(D).
\]
Pad by unobserved private lines to dimensions $a_0,b_0$, except that the $-\mathcal B_0$ alternative uses $b_0-1$ for $B$. Indeed, $D$ hits every position, so the endpoint rows already have those dimensions. In \eqref{eq:link} the only possible nonzero $\delta$ at $D$ is $-1$ when $m=2$, which cannot increase either dimension.

\subsection{Equalizing the participant tables}
For nonempty $W\subseteq D$ let $b_W(U)=\min\{|U\cap W|,|W|-1\}$. Projecting the group for $W$ off the space of secrets gives this rank. It is a participant-only linear rank in its own right, obtained by putting $z=0$. In alternative $\lambda$, let $n_{\lambda W}$ count occurrences of $W$ as a minimal set across the four functions and their levels. Before padding, the participant rank is
\[
              \sum_W n_{\lambda W} b_W(U)+G(U).
\]
The projected ranks add. In the space of secrets, each revealed target counts only once however many complete groups supply it. The number of independent revealed targets is exactly the sum $G$ in \eqref{eq:channels}.

Set $M_W=\max_\lambda n_{\lambda W}$ over all $4m+2$ alternatives. Add participant-only copies of $b_W$ to raise each multiplicity to $M_W$. The target rank for $h$ is
\begin{equation}\label{eq:padding}
 P(U)=\sum_{\varnothing\ne W\subseteq D} M_W b_W(U)+F(U)+2[U\ne\varnothing].
\end{equation}
In each alternative add two independent new lines shared by all participants, with two exceptions. For $+AB$ give just one such line, canceling the excess $N$. For $-ABx$ give the second line only to $D\setminus\{x\}$, canceling the excess $\xi$ because
\[
 [U=\{x\}]+[U\cap(D\setminus\{x\})\ne\varnothing]=[U\ne\varnothing].
\]
Thus the actual participant rank $P'$ is $P-\epsilon\delta$ for a link, $P-\xi$ for $-x$ and $P$ in every other case.

For clarity, let $\Delta P=P'-P$, let $\Delta b=-1$ in the $-\mathcal B_0$ alternative and zero otherwise, and use $\Delta u=u'-u$ and similarly for $v,w$. The changes in the other three columns of \eqref{eq:rank} are
\[
 \Delta P-\Delta u,\qquad
 \Delta b+\Delta P-\Delta v,\qquad
 \Delta b+\Delta P-\Delta u-\Delta v-\Delta w .
\]
For example, the $-\mathcal B_0$ row gives $0,J-1,0$, so it lowers precisely the $BU$ entries with no hits. For $-x$ all three expressions vanish. Substituting the remaining rows gives exactly Proposition~\ref{prop:alt}.

\paragraph{Cost of equalization.}
For one increasing integer function $g$ the number of levels with minimal set $W$ is
\[
                 g(W)-\max_{w_0\in W}g(W\setminus\{w_0\}).
\]
For $g_L$ this is at most six outside the last row of the defining table and at minimal members of that row. Indeed, at a minimal last-row set $r_L=5$ and $e\le1$. The only possible upward correction there is the extra unit at a pair for the other label's link, where $f=1$ offsets it.

Otherwise choose a minimum-size last-row subset $V\subsetneq W$ and delete a member of $W\setminus V$. The smaller set stays in that row with the same $\tau_L$. Hence $r_L$ decreases by one, $e$ decreases by at most one, and subtracting the increasing $f$ cannot enlarge this difference. A correction at the other label's pair can cost at most one further unit. The level count here is at most three. Finally $f\le1$ and $g_\Sigma\le3$. Thus $M_W\le 6+6+1+3=16$.

Since $\sum_W |W|=d2^{d-1}$, the first term in \eqref{eq:padding} costs at most $16d2^{d-1}$ summed over participant singletons. The remaining values there and $a_0,b_0$ are each $O(d)$. This completes the proof of Proposition~\ref{prop:alt}. \hfill$\square$

\section{Forcing all the variables}\label{sec:lists}
We now choose lists for which no single conditioned union test with fewer than $k$ inputs can see all the changes. Write
\[
             \mathcal F=\left\{T\cup\bigcup_{j\in J} S_j:J\subseteq[a]\right\}.
\]
We need only the families $\mathcal P_i$ and the three entries $AB,ABx,Ay$.

\subsection{Counting generators}
Suppose $\mathcal F$ contains $AB,ABx,Ay$ and meets every $\mathcal P_i$. Since $L_{m-1}=B$, it contains a set $BU$ with $Z(U)=\{m\}$. In particular $y\in U$ and $A\notin BU$. The intersection of $AB,Ay,BU$ is empty. Thus $T=\varnothing$ and every member of $\mathcal F$ is a union of generators $S_j$.

We will select for every $v\in E$ a member $F_v\in\mathcal F$ such that
\begin{equation}\label{eq:distinct}
 v\in F_v,\qquad \{v,w\}\not\subseteq F_v\cap F_w\quad(v\ne w).
\end{equation}
A generator used to cover $v$ in $F_v$ cannot also cover $w$ in $F_w$. Thus \eqref{eq:distinct} implies $a\ge k$. In both lists below start with
\begin{equation}\label{eq:fourtargets}
              F_A=Ay,\qquad F_B=AB,\qquad F_y=BU,\qquad F_x=ABx.
\end{equation}
These choices satisfy \eqref{eq:distinct} among themselves, as $U$ avoids $x$. For the remaining participants it is enough to choose targets omitting $x,y$ and satisfying \eqref{eq:distinct} among those participants. In particular any extra participants in $F_y$ cause no difficulty.

\paragraph{A list for every $k\ge4$.}
Use all $d$ singleton participants in order, from $x$ to $y$. For each interior participant $v$ at position $j$ choose a set in $\mathcal F\cap\mathcal P_{j-1}$. Its participant part is exactly $\{v\}$. This proves \eqref{eq:distinct}, including the case $k=4$ when there are no interior positions.

\subsection{A long list on the middle levels}
For the quantitative bound we first produce a list internal to a set of $d_0$ participants. M\"uller and Jimbo \cite{unions} study cyclic lists with distinct consecutive unions. Condition \eqref{eq:clean} requires more. A union must contain no third member. For example, $12,23,34,13,15$ has distinct cyclic unions $123,234,134,135,125$, but $12\cup23$ contains $13$. Here digits denote elements.

\begin{lemma}\label{lem:middle}
For $d_0\ge9$ there is a list of distinct equal-size subsets of a $d_0$-set, each of size at least three, with \eqref{eq:clean} and length at least
\[
                    c_0\,\frac{2^{d_0}}{d_0^{3/2}\sqrt{\log_2 d_0}}
\]
for an absolute $c_0>0$. More precisely, setting $k=d_0+7$, the length is at least the right side of \eqref{eq:signed} with $c=1/2048$.
\end{lemma}
\begin{proof}
For an odd integer $b=2r+1\ge3$, let $t(b)$ be the least positive $t$ with $\binom{t}{\lfloor t/2\rfloor}\ge b$. Choose the largest such odd $b$ with $b+t(b)\le d_0$. Use $b$ positions for the main sets and $t=t(b)$ disjoint positions for tags. Any remaining positions are unused.

The middle levels theorem of M\"utze \cite{middle} gives a Hamilton cycle in the inclusion graph of the $r$- and $(r+1)$-subsets of $[b]$. Write it cyclically as
\[
 T_1,U_1,T_2,U_2,\ldots,T_N,U_N,\qquad
 N=\binom br,\qquad U_i=T_i\cup T_{i+1}.
\]
Each $U_i$ occurs once. Color every upper set $U$ by $\sum_{j\in U}j$ modulo $b$. Through a fixed $r$-set the upper sets have distinct colors, since their added positions are distinct modulo $b$. Give the $b$ colors distinct tags of size $\lfloor t/2\rfloor$ and write $R(U)$ for the tag of the color of $U$.

For each $i$ in order output the two sets
\begin{equation}\label{eq:tags}
               T_i\cup R(U_{i-1}),\qquad T_i\cup R(U_i).
\end{equation}
They are different because $U_{i-1}$ and $U_i$ are distinct through $T_i$. All outputs have the same size, at least three since $b\ge5$. Within the pair in \eqref{eq:tags}, a list member contained in its union must have main part $T_i$, giving only the two displayed choices.

Across the step from the second output at $i$ to the first at $i+1$, the union is $U_i\cup R(U_i)$. A contained output has main part $T\subset U_i$ and tag exactly $R(U_i)$ by equal tag size. The upper set $U'$ that supplied its tag contains $T$ and has the same color as $U_i$. Local distinctness of colors gives $U'=U_i$. The cycle uses $U_i$ only between $T_i$ and $T_{i+1}$, so these are precisely the two outputs at this step. This proves \eqref{eq:clean} after cutting the cycle into a list.

Here is an explicit estimate. Write $B_n=\binom n{\lfloor n/2\rfloor}$. For $d_0\ge9$ we have $b\ge5$ and $t\ge4$. The inequalities
\[
       B_n\ge\frac{2^n}{\sqrt{2(n+1)}},\qquad
       2^t<2b\sqrt{2t},\qquad t\le 2\lceil\log_2 b\rceil
\]
can be seen directly. For even $n=2j\ge2$ the stronger bound $B_{2j}\ge4^j/(2\sqrt j)$ follows by induction, using $B_{2j+2}/B_{2j}=4(1-1/(2j+2))$. For odd $n$ use $2B_n=B_{n+1}$ and the even bound. Now use $B_{t-1}<b$ for the second inequality. For the third, choose one position from each of $\lceil\log_2 b\rceil$ disjoint pairs.

Since $B_{t+1}\ge B_t+2$ for $t\ge4$, we have $t(b+2)\le t+1$. Maximality of $b$ yields $d_0\le b+t+2$. Hence
\[
     2N=2B_b\ge\frac{2^{b+1}}{\sqrt{2(b+1)}}
         >\frac{2^{d_0}}{8b\sqrt{t(b+1)}} .
\]
With $d_0=k-7$, $b+1\le k$ and $t\le3\log_2 k$, the last expression is at least $2^k/(2048\,k^{3/2}\sqrt{\log_2 k})$.
\end{proof}

\subsection{Joining the long list to the required pairs}
Let $k\ge16$ and $d_0=k-7$. Use a core $D_0=\{c_1,\ldots,c_{d_0}\}$ and five other participants $p,q,x,z,y$. For the full list concatenate, in order,
\begin{enumerate}[leftmargin=*,label=\textup{(\roman*)}]
\item the singleton $x$,
\item the pairs $pc_1,\ldots,pc_{d_0},qc_{d_0},\ldots,qc_1$,
\item the singleton $z$,
\item the list from Lemma~\ref{lem:middle} on $D_0$,
\item the singleton $y$.
\end{enumerate}
This is an antichain. Consecutive pairs in (ii) share an endpoint, including the transition between the two runs. Their union contains no third listed pair and at most two core elements. At joins with a singleton, the singleton occurs nowhere else and the antichain property excludes other hits. Together with Lemma~\ref{lem:middle} this gives \eqref{eq:clean}.

As before, suppose $\mathcal F$ meets every $\mathcal P_i$ and contains $AB,ABx,Ay$. Use \eqref{eq:fourtargets}. For $z$ take a target from the positive link change whose receiver is the singleton $z$. This target omits $x,y$ but may contain core elements. For every pair in (ii) we have a target with exactly that hit. Its participant part equals the pair itself. Indeed, adding any other core member or the other one of $p,q$ produces a second pair, and $x,z,y$ each give a singleton hit.

Assign each of $p,q,c_1,\ldots,c_{d_0}$ a distinct incident pair. Use the edges from each vertex to its successor on the cycle
\[
                  p\longrightarrow c_1\longrightarrow q
                       \longrightarrow c_2\longrightarrow p
\]
and assign $pc_j$ to $c_j$ for $j\ge3$. Take the targets for those pairs as the corresponding $F_v$. Two distinct pairs cannot both contain the same two vertices. None contains $z$, so the choice for $z$ causes no conflict. This proves \eqref{eq:distinct} and hence $a\ge k$. This argument also accounts for core positions unused by the middle levels construction.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
For either list, if $a<k$ then at least one alternative in Proposition~\ref{prop:alt} agrees with $h$ on every member of $\mathcal F$, including $T$. Quotienting and grouping its subspaces as in Section~\ref{sec:intro} proves (i) and yields a binary entropy realization.

The table is integral and normalized by construction. For monotonicity take two nested sets as inputs without conditioning. To check submodularity for $P,Q$ take the three inputs $P\setminus Q,Q\setminus P,P\cap Q$. The ranks of all four sets in the submodularity inequality occur in this linear table. Both tests use fewer than $k$ variables. This proves that $h$ is a polymatroid, without invoking any property of $h$ in the construction of its alternatives.

Lemma~\ref{lem:path} and the evaluation following \eqref{eq:rank} give (ii). For the joined list, $\min(p,n)\ge m$ by \eqref{eq:counts}, and $m$ is at least the length in Lemma~\ref{lem:middle}. This gives (iii). The singleton estimate follows from Proposition~\ref{prop:alt}.
\end{proof}

\section{Consequences for the dual cones}\label{sec:dual}
\begin{proof}[Proof of Corollary~\ref{cor:main}]
Fix one of the cones and take $h$ from Theorem~\ref{thm:main}. Every valid form pulled back from fewer variables is nonnegative on $h$. For $k\ge16$, so is any valid form with either count below the right side of \eqref{eq:signed}. These properties persist under joint nonnegative combination and limits. Yet $\Phi_0$ is negative on $h$.

To see that a separating extreme ray exists, let $r_S(U)=[S\cap U\ne\varnothing]$ for nonempty $S\subseteq E$. This is the rank of one line shared by the labels of $S$, and lies in all the cones under consideration. These ranks span the table space. Indeed, for $g=\sum_S a_S r_S$ we have
\[
             g(E)-g(E\setminus V)=\sum_{\varnothing\ne S\subseteq V} a_S.
\]
The values successively determine the coefficients in order of increasing size of $V$. Thus evaluation at $r_*=\sum_S r_S$ is strictly positive on every nonzero dual form. On the intersection of the closed dual cone with the unit sphere it has a positive minimum. Consequently $\{\Phi:\Phi\text{ is valid},\ \Phi(r_*)=1\}$ is a compact base.

The minimum of $\Phi(h)$ on that base is negative. An extreme point of the minimizing face is extreme in the base, so it generates a separating extreme ray. It is outside the closed conic hull described above, and for $k\ge16$ obeys both bounds in \eqref{eq:signed}.
\end{proof}

The minimizing face and its extreme point may depend on the field or on the choice of the entropy cone. The common explicit separator \eqref{eq:path} need not itself generate the selected ray. In particular the argument does not imply that the linear and entropy cones share an extreme inequality.

\section{Reproducible finite checks}\label{sec:checks}
The accompanying program uses the Python 3.10 standard library or later. It is embedded after \verb|\end{document}|. With the source named \texttt{paper.tex}, run
\begin{verbatim}
sed -n 's/^%Q15 //p' paper.tex > verify.py
python3 verify.py --large
\end{verbatim}
Keep assertions enabled. Omitting \verb|--large| skips the full rank calculation on 16 labels.

\paragraph{All small lists.}
Fix $x,y$ and enumerate the ordered antichains satisfying \eqref{eq:clean} with these endpoints on $d=2,\ldots,6$ participants, allowing unused positions. The respective counts are $1,2,6,32,354$. On these $395$ lists and $8{,}094$ alternatives the program checks the four functions, padding, polymatroid axioms of $h$, disjointness, $\Phi_0(h)=\Psi(h)=-1$, and agreement between \eqref{eq:attain} and the direct coefficient expansion \eqref{eq:expanded}. The test includes the adjustment for unused participants when $m=2$. It also checks the four-variable relabelling and chain-rule identities for the copy argument by comparing integer coefficients.

\paragraph{Representations and unions.}
The program constructs share matrices for the singleton lists on $4,5,6$ labels and the list $(1,23,34,5)$ on five participants, where digits denote participants. Gaussian elimination over $\mathbb F_2,\mathbb F_3,\mathbb F_5$ checks $12{,}192$ subset ranks across $180$ matrices. For the singleton examples on $4,5$ labels, respectively, all $1{,}433$ and $75{,}416$ conditioned lists have at least one alternative agreeing on every tested set. We take $k-1$ inputs up to permutation, remove $T$ from each and allow empty inputs.

\paragraph{Longer lists.}
For $b=3,5,7$ the tagged lists have lengths $6,20,70$. For $b=5,7$ the joined lists have lengths $41,97$ on $16,19$ labels. The 16-label rank calculation gives $83$ coordinates of each sign in total and $83$ positive and $80$ negative interior coordinates for $\Psi$. At 19 labels only the set system is checked. Finite tests supplement the all-field and general proofs.

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

% References follow the declarations.

\end{document}